\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdfauthor={Peter Graham},pdftitle={Sharpness for the XY model in dimensions five and higher}]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\m}{\beta_{\mathrm m}}
\newcommand{\ex}{\beta_{\mathrm{exp}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Sharpness for the XY model in dimensions five and higher}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 16, 2026}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\begin{abstract}
For the nearest-neighbor XY model on $\Z^d$ with $d\ge5$, we prove exponential
decay of two-point correlations at every inverse temperature below the onset of
spontaneous magnetization, with an explicit decay rate. Thus the
exponential-decay and magnetization thresholds coincide (sharpness of the phase
transition), answering for the XY model in these dimensions the sharpness part
of the question that Duminil-Copin records as open for continuous-spin $O(n)$
models. Using the Brydges--Fröhlich--Spencer random-walk representation in
Lammers's direct XY form, we compare each walk's weight across two inverse
temperatures. By the Fröhlich--Simon--Spencer infrared bound and a lattice
Green's function estimate, each step of an $n$-step walk contributes one to the
derivative of its log weight with respect to $\log\beta$, while each of its
$n+1$ visits costs on average at most $3/5$; integrating in $\log\beta$
therefore gives a factor exponentially small in the walk length. Exact rational
computations by two independent methods bound the finite partial sums of the
dimension-five return-probability series, and Lean verifies their infinite
tails together with the deduction of the decay bound from the stated walk and
energy estimates.

This work has not yet been reviewed by experts.
The proofs, computations, Lean formalization, code and text were produced
by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
For a finite box $\Lambda\subset\Z^d$, the nearest-neighbor XY (plane rotator)
model at inverse temperature $\beta>0$ assigns angles $\theta\in[0,2\pi)^\Lambda$
the probability density proportional to $\exp(\beta\sum_{\{u,v\}} C_{uv})$ with
respect to uniform product measure, where $C_{uv}=\cos(\theta_u-\theta_v)$ and
the sum runs over unordered nearest-neighbor pairs in $\Lambda$. Let
$G_\beta(x)$ be the infinite-volume limit of $\langle C_{0x}\rangle$ with free
boundary conditions, and let $m(\beta)$ be the limiting expectation of
$\cos\theta_0$ on growing cubes with exterior angles fixed to zero. Put
\[
 \ex=\sup\{\beta>0:\exists c>0\ \forall x,\ G_\beta(x)\le e^{-c\norm{x}_2}\},
 \qquad \m=\inf\{\beta>0:m(\beta)>0\}
\]
(any norm on $\Z^d$ gives the same $\ex$). Here we prove sharpness of the phase
transition ($\ex=\m$) for the nearest-neighbor XY model in every dimension
$d\ge5$, with an explicit exponential decay rate throughout $(0,\m)$.

For one-component (Ising-type) models, sharpness was proved by Aizenman
\cite{aiz}, Aizenman--Barsky--Fernández \cite{abf} and
Duminil-Copin--Tassion \cite{dct}; those proofs rely on monotone graphical
representations unavailable for continuous spins. For continuous-spin $O(n)$
models in $d\ge3$, Duminil-Copin \cite{dc} records that sharpness and
continuity of the phase transition remain open, and D'Alimonte and Lammers
\cite{dl} note that both remain open for the XY model in every $d\ge3$. Below
the susceptibility threshold
$\beta_\chi=\inf\{\beta>0:\sum_x G_\beta(x)=\infty\}$, XY correlations already
decay exponentially by Rivasseau's extension of the Simon--Lieb inequality
\cite{riv}, so the open question is whether susceptibility can diverge while
magnetization vanishes (hence our theorem gives $\ex=\beta_\chi=\m$ for
$d\ge5$). Fernández, Fröhlich and Sokal's discussion of critical exponents
\cite{ffs} implicitly assumes that no such interval occurs. For sufficiently
spread-out XY interactions in $d>4$, Duminil-Copin, Markar, Panis and Slade
\cite{dmps} prove near-critical two-point decay and mean-field susceptibility
and correlation-length bounds up to $\beta_\chi$, rather than nearest-neighbor
interactions and $\m$. Our method requires $d\ge5$ because the infrared Fourier
majorant fails to be square-integrable for $d\le4$; the cases $d=3,4$,
higher-component $O(n)$ models ($n\ge3$), and continuity of the transition
($m(\m)=0$) remain open.

\begin{theorem}\label{thm}
For $d\ge5$, we have $\ex=\m$. More precisely, if $0<a<b$ and $m(b)=0$, then
\begin{equation}\label{decay}
 G_a(x)\le\exp\!\left[-\tfrac25\min\{\log(b/a),\log(5/3)\}\norm{x}_1\right]
 \qquad(x\in\Z^d),
\end{equation}
and the same bound holds for $G_J(u,v)$ with $\norm{u-v}_1$ in place of
$\norm{x}_1$ for every pair of vertices $u,v$ in a finite subgraph of $\Z^d$
with free boundary conditions and couplings $J$ in $[0,a]$. Moreover,
$1/d\le\m<1.16/d$.
\end{theorem}

In \eqref{decay} we can let $b$ approach $\m$ from below without knowing
$m(\m)$. The lower bound $1/d\le\m$ is the classical high-temperature
expansion, while $\m<1.16/d$ combines the Fröhlich--Simon--Spencer infrared
bound \cite{fss} with the dimension-five value of the simple-random-walk
Green's function at the origin, which bounds it for all $d\ge5$.

\subsection*{Proof overview}
The proof combines classical ingredients---the Brydges--Fröhlich--Spencer
random-walk representation in Lammers's direct XY form, Ginibre's inequalities,
the Lebowitz pairing bound, and the Fröhlich--Simon--Spencer infrared bound
with Fröhlich's observation \cite{fro} that $m(b)=0$ removes the delta mass at
zero momentum---in a walk-by-walk temperature comparison up to $\m$ that needs
no a priori susceptibility bound. Writing $G_\beta(0,x)$ as a sum over walks
$p$ from $0$ to $x$ of positive weights $q_\beta(p)$, each obtained by
weakening the bonds at every visited site with a random mark $s_i\in[0,1]$, we
prove that for an $n$-step walk and $\beta\le b$,
\[
 \frac{d\log q_\beta(p)}{d\log\beta}\ge n-\tfrac35(n+1).
\]
Here each step contributes $1$, while the zero-atom infrared bound and the
$d=5$ lattice Green's function bounds keep each visit's mark-averaged energy
loss below $3/5$. Integrating from $a$ to $b'=\min(b,5a/3)$ and using
$n\ge\norm x_1$ and $G_{b'}(0,x)\le3/5$ yields \eqref{decay}.
Section~\ref{sec:verif} specifies the Lean and exact-arithmetic checks and what
remains a written proof.

\section{Walk weights}\label{sec:walks}
On a finite graph with nonnegative bond strengths $J$, write $Z(J)$ for the
partition function and $G_J(x,y)=\langle C_{xy}\rangle_J$ with free boundary
conditions. We use Ginibre's inequalities \cite{gin} in the form $G_J\ge0$ and
$\operatorname{Cov}_J(C_{xy},C_{uv})\ge0$. Thus $Z$ and $G$ increase with the
couplings, and in particular free correlations have limits by exhaustion.
Supporting proofs are collected in Appendix~\ref{checks}.

Expanding each factor $\exp(J_{uv}\cos(\theta_u-\theta_v))$ in powers of
$e^{\pm i(\theta_u-\theta_v)}$ and integrating over the angles expresses
$Z(J)G_J(x,y)$ as a sum over multigraphs of oriented arrows with divergence
$\delta_x-\delta_y$ (a net source at $x$ and sink at $y$), weighted by
$\prod_{u,v}(J_{uv}/2)^{n_{uv}}/n_{uv}!$. Lammers \cite[Lemma~3.5 and Remark~3.7]{lam} derived the
Brydges--Fröhlich--Spencer walk expansion \cite{bfs} directly for XY from these
currents by exploring one step at a time and averaging uniformly over the local
time removed at the target (Strategy~II). Identity \eqref{step} and walk mass
\eqref{mass} below restate this uniformly averaged exploration with the removed
local time parametrized as a multiplicative mark $s\in[0,1]$: if the current
vertex $x$ has $k$ arrivals, there are $k+1-\iota$ outgoing arrows and $\iota$
available stops, where $\iota=\mathbf1_{\{x=y\}}$, and deleting a uniformly
chosen arrow (or stopping) produces the integral in $s$.

Multiply all bonds incident to $x$ by $\sqrt s$ to obtain $J[x,s]$.
With $R=Z(J[x,s])/Z(J)$ and $\iota=\mathbf1_{\{x=y\}}$, Appendix~\ref{checks}
proves
\begin{equation}\label{step}
 G_J(x,y)=\iota\int_0^1 R\,ds+
 \sum_{z\sim x}\frac{J_{xz}}2\int_0^1 R\,s^{\iota/2}G_{J[x,s]}(z,y)\,ds .
\end{equation}
Since $R\le1$ and $G_{J[x,s]}\le G_J$, we obtain the matrix inequality
$G_J\le I+(J/2)G_J$ entrywise.

Iterating \eqref{step} produces a completed walk $p=(x_0,\ldots,x_n=y)$ with a
mark $s_i\in[0,1]$ at each visit, including the final stop; the walk may depart
from $y$ on earlier visits before stopping there. Put $J_0=J$ and
$J_{i+1}=J_i[x_i,s_i]$. For constant strength $\beta>0$, the partition ratios
telescope to give the walk mass
\begin{equation}\label{mass}
 q_\beta(p)=(\beta/2)^n\int_{[0,1]^{n+1}} A_p(s)
 \frac{Z(J_{n+1})}{Z(J_0)}\,ds,\qquad
 A_p(s)=\prod_{i<n}\frac{J_i(x_i,x_{i+1})}{\beta}
 s_i^{\mathbf1_{\{x_i=y\}}/2}.
\end{equation}
For example, a walk $x,y,x,y$ stops on its second visit to $y$ and has four
marks. The monomial $A_p$ is independent of $\beta$ and nondecreasing in each
mark. Appendix~\ref{checks} shows that the masses sum to $G_J(x_0,y)$; the same
expansion holds for nonconstant strengths using the actual step factors.

We also use the upper pairing (Lebowitz) bound (compare Lebowitz \cite{leb},
Bricmont \cite{bri} for multicomponent rotators, and
\cite[Theorem~12.2]{ffs}), normalized for unit-circle spins and including
coincident sites, which Appendix~\ref{checks} proves directly by the same
deletion rule:
\begin{equation}\label{pair}
 \operatorname{Cov}_J(C_{xw},C_{uv})\le
 \tfrac12\{G_J(x,u)G_J(w,v)+G_J(x,v)G_J(w,u)\}.
\end{equation}

\section{Energy change at one visit}\label{sec:energy}
Fix $b>0$ with $m(b)=0$. Let $D$ be the step distribution of simple random walk
on $\Z^d$, let $X(k)=\widehat D(k)=d^{-1}\sum_{j=1}^d\cos k_j$ be its Fourier
transform, and let $\E$ denote normalized integration over $[-\pi,\pi]^d$.
Define the lattice Green's function at the origin $g$, the weighted return sum
$M$, and the combined constant $c$ by
\[
 g=\E\frac1{1-X},\qquad M=\E\frac{X^2}{(1-X)^2},\qquad c=g(g-1)+M.
\]
Appendix~\ref{checks} proves $g<29/25$ and $M<2/3$ for all $d\ge5$ (at $d=5$,
$g\approx1.156$ and $M\approx0.622$). Set $\lambda=bd$, define the scaled step
kernel $T=\lambda D$, and write $B=T*G_b$ for its convolution with $G_b$. We
claim
\begin{equation}\label{infra}
 \lambda\le g,\qquad \norm B_2^2\le M,\qquad B(0)\le\lambda(g-1).
\end{equation}
The proof in Appendix~\ref{checks} uses $m(b)=0$ to remove the Fourier atom at
zero; this is the only place where absence of magnetization enters the decay
estimate.

Take a finite subgraph of the nearest-neighbor lattice $\Z^d$. For couplings
$0\le K\le b$, define the mean energy $H(K)=\sum_{\{u,v\}} K_{uv}G_K(u,v)$. Let
$L$ be obtained from $K$ by scaling all bonds incident to $x$ by $r\in[0,1]$.
Then
\begin{equation}\label{energy}
 \frac d{dr}H(L)\le 2B(0)+2\norm B_2^2\le 2c.
\end{equation}
Indeed, the direct derivative is $\sum_w K_{xw}G_L(x,w)\le 2B(0)$, and by
\eqref{pair} the remaining covariance term satisfies
\begin{align*}
 &\sum_w K_{xw}\sum_{\{u,v\}}L_{uv}\operatorname{Cov}_L(C_{xw},C_{uv})
 \le \tfrac12\sum_{w,u,v}K_{xw}L_{uv}G_L(x,u)G_L(w,v)\\
 &\qquad\le 2\sum_v\left(\sum_u T(v-u)G_b(u-x)\right)
                  \left(\sum_w T(w-x)G_b(v-w)\right)=2\norm B_2^2 .
\end{align*}
The first bound sums over ordered pairs; in the second, each coupling is
bounded by twice the corresponding entry of $T$ and each correlation by its
free infinite-volume limit at $b$. Integrating \eqref{energy} over
$r\in[\sqrt{s_i},1]$ gives
\begin{equation}\label{drop}
 H(J_i)-H(J_{i+1})\le 2c(1-\sqrt{s_i})\qquad (0<\beta\le b).
\end{equation}

\section{Comparing temperatures}\label{sec:compare}
Fix a completed walk $p$ and normalize the integrand in \eqref{mass} to a
probability density on $[0,1]^{n+1}$, writing $\E_p$ for its expectation. This
density is continuous and nondecreasing in each coordinate, since both $A_p$
and the numerator $Z(J_{n+1})$ are; hence so is each marginal. By Chebyshev's
integral inequality applied to each marginal, $\E_p\sqrt{s_i}\ge\int_0^1\sqrt s\,ds=2/3$, including at the final
stop. Concretely, fixing the other coordinates, integrating
$(f(s)-f(t))(\sqrt s-\sqrt t)\ge0$ over $[0,1]^2$ for the conditional weight
$f$, and then integrating over the remaining marks yields the inequality.

\begin{proof}[Proof of \eqref{decay}]
All weakened couplings $J_i$ scale linearly with $\beta$, so
$\partial_{\log\beta}\log Z(J_i)=H(J_i)$. Differentiating \eqref{mass} for a
single walk is justified on any compact interval of positive temperatures by
compactness of the mark cube. Telescoping and applying \eqref{drop} give
\begin{equation}\label{cost}
 \frac{d\log q_\beta(p)}{d\log\beta}
 =n-\sum_{i=0}^n\E_p[H(J_i)-H(J_{i+1})]
 \ge n-\tfrac{2c}3(n+1)\ge\tfrac25 n-\tfrac35 .
\end{equation}
Here $2c/3<(2/3)[(29/25)(4/25)+2/3]<3/5$. Set $b'=\min(b,5a/3)$; the cap
$5a/3$ ensures that the prefactor $(b'/a)^{3/5}(3/5)$ below is at most $1$.
On a finite box $\Lambda\subset\Z^d$ with free boundary conditions, write
$G_{\beta,\Lambda}(u,v)$ for the two-point correlation at constant coupling
$\beta$. Integrating \eqref{cost} over $[a,b']$, summing over all completed
walks from $0$ to $x$, and using $n\ge\norm x_1$ give
\[
 G_{a,\Lambda}(0,x)\le
 (b'/a)^{3/5}e^{-(2/5)\log(b'/a)\norm x_1}G_{b',\Lambda}(0,x).
\]
For $x\ne0$, \eqref{step} gives $G_{b',\Lambda}(0,x)\le G_b(x)\le B(x)$; since
$B(x)=B(-x)$, we have $\norm B_2^2\ge2B(x)^2$ and hence
$B(x)\le\sqrt{M/2}<3/5$. Thus $(b'/a)^{3/5}(3/5)\le(5/3)(3/5)=1$. At the
origin, use $G_a(0)=1$. Exhaustion and monotonicity prove \eqref{decay}, and
monotonicity in the couplings gives the same bound for $G_J(u,v)$ with
$\norm{u-v}_1$ on every finite subgraph of $\Z^d$ with free boundary conditions
and couplings in $[0,a]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
First, we show that $m(a)=0$ for $a<1/d$, hence $\m\ge1/d$. In
$\Lambda_R=[-R,R]^d\cap\Z^d$, redirect each exit bond to a common ghost vertex
$z$, keeping parallel bonds labeled. Write $J_0$ for the couplings of this
graph, all equal to $a$. Rotating $z$ to angle zero gives the aligned boundary
expectation $m_R(a)=G_{J_0}(0,z)$. For $ad<1$, iterating \eqref{step} for $R$
steps gives $m_R(a)\le(ad)^R\to0$, so $m(a)=0$.

Next, Appendix~\ref{checks} shows by a ghost-vertex walk decomposition that
exponential decay of $G_a$ implies $m(a)=0$, hence $\ex\le\m$. Together with
\eqref{decay}, monotonicity in $\beta$, and $bd\le g<29/25=1.16$ whenever
$m(b)=0$ (from \eqref{infra}), this proves $1/d\le\ex=\m\le g/d<1.16/d$.
\end{proof}

\section{Formal and computational verification}\label{sec:verif}
The exact Python scripts (taking a few seconds) and Lean~4 formalization are
archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25300747}{doi:10.5281/zenodo.25300747})
and in the \href{https://github.com/6/clank-lab/tree/xy-sharpness-v1/results/xy-sharpness}{accompanying repository},
whose README gives reproduction commands and software versions. Lean checks two
parts of the proof, both stated in \texttt{Challenge.lean} and rechecked by an
independent Lean proof checker (\texttt{nanoda}) with only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound} allowed: (a) convergence and
both infinite tail bounds in Appendix~\ref{checks}, and (b) the deduction of
\eqref{decay} on a finite free graph from the walk-weight, energy-drop and
mark-density hypotheses below. The spin model, walk representation, correlation
and infrared inequalities, moment expansion, dimension monotonicity, exhaustion
and ghost-vertex argument remain written proofs in
Sections~\ref{sec:walks}--\ref{sec:compare} and Appendix~\ref{checks}.

For a finite free graph with distinct endpoints, write $\alpha=\log a$,
$\gamma=\log b'$, $\rho=\norm x_1$, and $\ell_p(t)=\log q_{\exp t}(p)$ for
walks $p$ of length $n_p$. The Lean theorem \texttt{Rotor.Five.main\_of\_inputs}
assumes:
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item $\alpha<\gamma$, $e^{\gamma-\alpha}\le5/3$, $1\le g\le29/25$,
$0\le M\le2/3$, and $\rho\le n_p$ for every walk $p$;
\item the sums of $e^{\ell_p(t)}$ at $\alpha$ and $\gamma$ converge to values
$U$ and $V$ (in the sense of \texttt{HasSum}), with $V\le3/5$;
\item on $[\alpha,\gamma]$, $\ell_p$ has derivative
$\ell_p'(t)=n_p-\sum_{i=0}^{n_p}\Delta_{pi}(t)$, with interior bounds
$\Delta_{pi}(t)\le2[g(g-1)+M]\delta_{pi}(t)$ and $\delta_{pi}(t)\le1/3$, where
$\Delta_{pi}$ is the mean energy drop and $\delta_{pi}$ is the mean of
$1-\sqrt{s_i}$.
\end{itemize}
From these hypotheses, \texttt{Rotor.Five.main\_of\_inputs} proves
$U\le\exp[-(2/5)(\gamma-\alpha)\rho]$. Three companion theorems assemble the
inputs: \texttt{comparison\_of\_visits} derives the bounds on
$V,\Delta_{pi},\delta_{pi}$ from $2V^2\le M$, the local energy-response bounds
and continuous nondecreasing mark densities; \texttt{gaussian\_tails} proves
convergence and both tail bounds in the table of Appendix~\ref{checks} directly
from the iterated five-angle moment integral on $[0,\pi]$; and
\texttt{certified\_comparison} combines those tails with the given finite
partial-sum ceilings and dimension comparison to deduce \eqref{decay} on $U$
for abstract walk data satisfying \texttt{LocalInputs} ($0<a<b$,
$b'=\min(b,5a/3)$).

Outside Lean, two independent exact rational Python computations (convolution
and recurrence) verify the finite partial sums through $j=400$ in the table of
Appendix~\ref{checks}, and an independent test on a $4$-cycle checks the arrow
and walk expansions through degree ten in $\beta/2$ (2,047 walks).

\begin{appendices}
\section{Supporting proofs}\label{checks}
\paragraph{Ginibre's inequalities.}
For the covariance, take two independent copies with angles $\phi+\psi$ and
$\phi-\psi$. The map $(\phi,\psi)\mapsto(\phi+\psi,\phi-\psi)$ is a
surjective continuous homomorphism of compact tori, so it pushes product Haar
measure forward to product Haar measure. The covariance is half the expectation
of the product of the two replica differences. Each difference is
$-2\sin\phi_{xy}\sin\psi_{xy}$, writing subscripts for angle differences.
Expanding the doubled weight in powers of $2J_{ij}\cos\phi_{ij}\cos\psi_{ij}$
gives squares of real integrals with nonnegative coefficients. Nonnegativity of
$G_J$ follows from the arrow expansion below.

\paragraph{Deletion and completeness.}
We prove \eqref{step} and \eqref{mass}. Expanding the exponential in the two
orientations and integrating the angles writes $Z(J)G_J(x,y)$ as the sum over
arrow configurations with divergence $\delta_x-\delta_y$ of
$\prod_{uv}(J_{uv}/2)^{n_{uv}}/n_{uv}!$; the two signs in the cosine give equal
sums by reversal. With $k$ arrivals at $x$, choose uniformly among
$k+1-\iota$ departures and $\iota$ stops, where $\iota=\mathbf1_{\{x=y\}}$.
Deleting a chosen arrow $x\to z$ cancels its multiplicity against the factorial
and leaves a factor $J_{xz}/2$. The remaining incident degree is $2k-\iota$,
whereas for a stop the unchanged degree is $2k$. In both cases the displayed
integrand in \eqref{step} supplies $\int_0^1s^k\,ds=1/(k+1)$, and reinsertion
reverses the operation. Since $R\le1$ and $G_{J[x,s]}\le G_J$, the entrywise
matrix bound follows.

To check completeness, scale all bonds by $w$. Iterating \eqref{step} to depth
$k$ and canceling partition denominators gives
\[
 Z(wJ)G_{wJ}(x,y)=
 \sum_{\substack{p:x\to y\\ |p|<k}} Z(wJ)q_{wJ}(p)+w^k R_k(w),
\]
where $|p|$ counts steps and $q_{wJ}$ uses the actual bond strengths. Each
unfinished prefix contributes $k$ factors of $w$, leaving in $R_k$ a weighted
integral of $Z(wJ_k)G_{wJ_k}(x_k,y)$. In a completed term, only
$Z(wJ_{|p|+1})$ remains inside the integral besides the step and mark factors.
By the arrow expansion, all three expressions therefore have nonnegative power
series. For each weakened graph the absolute arrow sum is bounded by
$\exp(|w|\sum_e J_e)$ uniformly in the marks. At degree $j$ take $k=j+1$: the
remainder and every completed walk of length at least $k$ contribute zero, so
the coefficients agree with the sum over all completed walks. Tonelli's theorem
at $w=1$ and division by $Z(J)$ give $G_J(x,y)=\sum_p q_J(p)$.

\paragraph{The pairing bound.}
We prove \eqref{pair} with the same deletion rule. First take the charge
expansion with sources $x,u$ and sinks $w,v$, with all slots labeled. Follow
the first source from $x$. At its current vertex let $f$ indicate the presence
of the second source $u$, let $\iota$ count sink slots there, and let $k$ count
arrivals. There are $k+1+f-\iota$ departures and $\iota$ possible stops. To
integrate the choice denominator $1/(k+1+f)$, weaken as before and insert
$s^{(f+\iota)/2}$ on departure or $s^{(f+\iota-1)/2}$ on stopping; indeed, the
remaining degrees are $2k+f-\iota$ and $2k+1+f-\iota$, respectively.

Group terms by the sink $j$ chosen at the stop, and call the other sink $l$.
The extra factors relative to a single walk to $j$ are $\sqrt s$ at visits to
$u$ and to $l$, counting both if they coincide. The remaining normalized
expansion is $G_{J_{n+1}}(u,l)\le G_J(u,l)$. Dropping the extra factors and
summing bounds this pairing by $G_J(x,j)G_J(u,l)$. Completeness follows by the
same coefficient argument. Averaging this charge assignment and the one
interchanging $u,v$ gives, with $G=G_J$,
\[
 \langle C_{xw}C_{uv}\rangle_J\le G(x,w)G(u,v)
 +\tfrac12\{G(x,v)G(u,w)+G(x,u)G(v,w)\}.
\]
Subtracting the direct product gives \eqref{pair}.

\paragraph{Infrared estimates.}
Take a subsequential limit $P$ of the dot-product correlations on growing even
tori $(\Z/L\Z)^d$ ($L$ even). It dominates $G_b$, since every fixed box embeds
in large tori. In a cube $\Lambda_R=[-R,R]^d\cap\Z^d$ let $m_R$ denote the
aligned expectation defining $m$. Identifying exterior spins with a single
rotating spin gives this boundary condition by rotation invariance.
Identifications increase correlations by Ginibre's inequalities, as one sees by
adding bonds whose strength tends to infinity. This proves $m_R\downarrow m$ by
comparing nested cubes. For $x$ outside $\Lambda_R$, identifying the exterior
with the spin at $x$ gives $P(x)\le m_R(b)$, so $P$ vanishes at infinity.

We normalize the Fröhlich--Simon--Spencer infrared bound as follows.
On the even torus $(\Z/L\Z)^d$ with even side length $L$ and nearest-neighbor
coupling $b>0$, put $Q=I-D$ with counting measure, so that for any vector field
$v$,
\[
 \lambda\langle v,Qv\rangle = \frac{b}{2}\sum_{\{u,w\}} |v_u-v_w|^2
 \qquad(\lambda=bd).
\]
By reflection positivity on the even torus, Gaussian domination \cite{fss}
states that for every real $\mathbb R^2$-valued field
$h$ on the torus, the integral of $\exp[-\lambda\langle S+h,Q(S+h)\rangle]$
over product Haar measure for unit spins $S$ is maximal at $h=0$. Differentiate
twice along a real eigenfunction $f$ of $Q$ in one spin component; for
eigenvalue $\mu>0$ and unit eigenfunction $f$, this gives
$2\lambda\mu\langle\langle S^1,f\rangle^2\rangle_b\le1$. Summing over both spin
components and taking Fourier modes gives the unnormalized dot-product
correlation bound $0\le\widehat G(k)\le1/[\lambda(1-X(k))]$ for $k\ne0$. The
masses $\widehat G(k)$ divided by volume sum to one. A weak limit has Fourier
coefficients $P$ and, away from zero, density $w\le1/[\lambda(1-X)]$ relative
to normalized measure, by testing against continuous functions supported there
and taking Riemann sums. Its atom at zero is the limit of cube averages of $P$,
by dominated convergence of averaged characters, hence it vanishes. Integrating
the bound gives $\lambda\le g$. Since $1-X$ is comparable to $|k|^2$ near zero,
$w\in L^2$ for $d>4$. By positive convolution and Parseval's identity,
$\norm B_2^2\le\E(\lambda X w)^2\le M$. Finally \eqref{step} gives
$G_b\le\delta_0+B$, so that
\[
 B(0)\le\lambda\langle D,B\rangle
 \le\lambda^2\E X^2w\le\lambda(g-1),
\]
using $D(0)=0$ and $\E X=0$. This proves \eqref{infra}.

\paragraph{Two exact return sums.}
Put $r_d(j)=\E X^{2j}$. Symmetry under $X\mapsto-X$ and monotone convergence
give
\[
 g=\sum_{j\ge0}r_d(j),\qquad M=\sum_{j\ge1}(2j-1)r_d(j).
\]
Each moment decreases with $d$ by Jensen's inequality applied to the $d+1$
means obtained by omitting one of $d+1$ cosines. At $d=5$, exact rational
computation of the partial sums through $j=400$ yields the following upper
roundings.
\begin{center}
\begin{tabular}{lrr}
\hline
 & Partial sum rounded up to $10^{-6}$ & Tail bound\\
\hline
$g$ & $1.156292$ & $0.000100$\\
$M$ & $0.582443$ & $0.080000$\\
\hline
\end{tabular}
\end{center}
Here are two independent ways to reproduce the partial sums in the table.
Counting positive and negative steps in each coordinate gives
\[
 r_5(j)=\frac{(2j)!}{10^{2j}(j!)^2}a_j,\qquad
 a_j=\sum_{j_1+\dots+j_5=j}\binom{j}{j_1,\ldots,j_5}^{\!2}.
\]
First, compute these sums in successive dimensions by convolution with
$\binom ji^2$, where $i$ counts pairs on the last axis, starting in dimension
one with the value one at every index. Independently, put
$y=\sum_{i\ge0}z^i/(i!)^2$ and $F=y^5$; comparing coefficients in $yF'=5y'F$
gives
\[
 a_0=1,\qquad j a_j=\sum_{i=1}^j(6i-j)\binom ji^2a_{j-i}.
\]
In exact rational arithmetic, the convolution and the recurrence each give the
displayed upper roundings of the partial sums.

\paragraph{Tail.}
For $j>400$, symmetry and $\log t\le t-1$ on $t>0$ give
\[
 r_5(j)\le 2\E e^{-2j(1-X)}
 \le 2\left(\sqrt{\frac{5\pi}{32j}}+e^{-2j/5}\right)^5
 \le \tfrac25 j^{-5/2}.
\]
Indeed, on $|k|\le\pi/2$ use $1-\cos k\ge4k^2/\pi^2$ by concavity of sine on
$[0,\pi/4]$, and integrate the Gaussian on the line; elsewhere, use
$1-\cos k\ge1$. The two terms are bounded by $0.71/\sqrt j$ and $0.01/\sqrt j$,
using $\pi<22/7$ and $e^{2j/5}\ge2j^2/25$. Now $0.72^5<1/5$. The $M$ tail is at
most $(4/5)\int_{400}^\infty t^{-3/2}\,dt=2/25$, and dividing by $800$ gives
the $g$ tail since $2j-1\ge801$. This proves $g<29/25$ and $M<2/3$; exact
rational checks verify the inequalities in this argument.

\paragraph{Exponential decay implies zero magnetization.}
Continuing with the ghost vertex $z$ and couplings $J_0$ on $\Lambda_R$ from
the proof of Theorem~\ref{thm}, let $\partial_E\Lambda_R$ consist of the
labeled exits $(u,v)$ with $u\in\Lambda_R$ and $v\notin\Lambda_R$. Split a walk from $0$ to $z$ at its
first step into $z$. For a fixed exit $(u,v)$, write $p=(0,\ldots,x_i=u)$ for
the prefix inside $\Lambda_R$. With $A_p$ from \eqref{mass} for target $u$, we
get
\[
 m_R(a)=\frac a2\sum_{(u,v)\in\partial_E\Lambda_R}
 \sum_{\substack{p:0\to u\\p\subset\Lambda_R}}
 (a/2)^i\int_{[0,1]^{i+1}} A_p(s)\frac{Z(J_{i+1})}{Z(J_0)}\,ds .
\]
Indeed, the exit bond has strength $a\prod_{j<i:\,x_j=u}\sqrt{s_j}$, since $z$
has not been visited, and this product supplies exactly the factors for
departures from $u$ before the stop in \eqref{mass}. All continuations from $z$
sum to $G_{J_{i+1}}(z,z)=1$, leaving the integral in $s_i$ of the partition
ratio, just as for a stop at $u$.

For fixed marks, write $J_{i+1}=hJ_0$ with $0\le h_e\le1$, and delete the ghost
bonds to get $J_{\rm free}$. Then
\[
 \frac{Z(hJ_0)}{Z(J_0)}\le
 \frac{Z(hJ_{\rm free})}{Z(J_{\rm free})},
 \qquad
 \partial_{J_e}\log\frac{Z(hJ)}{Z(J)}=h_eG_{hJ}(e)-G_J(e)\le0
\]
by Ginibre's inequalities. Hence the inner sum is bounded by the free walk sum
$G_{a,\Lambda_R}(0,u)\le G_a(u)$, so
$m_R(a)\le(a/2)\sum_{(u,v)\in\partial_E\Lambda_R}G_a(u)$. There are
$2d(2R+1)^{d-1}$ exits, each with $\norm u_2\ge R$, so exponential decay of
$G_a$ implies $m(a)=0$.
\end{appendices}

\end{document}